\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=1in,vmargin=.9in,headheight=14pt,headsep=15pt,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{newtxtext}
\usepackage{amsmath,amsthm}
\usepackage{newtxmath}
\usepackage{microtype,booktabs,array,enumitem,mathtools}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage{fancyhdr,float,needspace}
\usepackage{hyperref}
\definecolor{ink}{HTML}{183951}
\definecolor{jade}{HTML}{006858}
\definecolor{rust}{HTML}{983E19}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=jade,urlcolor=jade,
  pdftitle={Universal logical gates on a fixed code: constant-rate quantum LDPC codes and four-dimensional locality},pdfauthor={Zipeng Wu}}
\setlist{itemsep=2pt,topsep=4pt,leftmargin=*}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newcommand{\F}{\mathbb F_2}
\newcommand{\Z}{\mathbb Z}
\newcommand{\cC}{\mathcal C}
\newcommand{\cF}{\mathcal F}
\newcommand{\cT}{\mathcal T}
\newcommand{\CCZ}{\mathsf{CCZ}}
\newcommand{\CZ}{\mathsf{CZ}}
\newcommand{\CX}{\mathsf{CX}}
\newcommand{\SW}{\mathsf{SWAP}}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\PU}{\mathrm{PU}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\pcr}[1]{\href{https://openrsi.foundation/openrsi-physics/commons/r/PCR-#1/}{Physics Commons, PCR-#1}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\size}[3]{[\![#1,#2,#3]\!]}
\newcommand{\dd}{\mathrm d}
\newcommand{\tr}{\mathsf T}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Universal logical gates on a fixed code\par}
\vspace{5pt}
{\Large Constant-rate quantum LDPC codes and four-dimensional locality\par}
\vspace{10pt}
{\large Zipeng Wu\par}
\vspace{2pt}
{\small ORCID: \href{https://orcid.org/0000-0002-9349-1325}{0000-0002-9349-1325}\par}
\end{center}
\vspace{3pt}
\begin{abstract}
A gate can spread one error to only a few qubits yet move it arbitrarily far. Qian et al. showed that gates of bounded spread can be universal on stabilizer codes of growing distance without changing the encoding. Can one also encode at constant rate, or require geometric locality? We answer both questions with separate binary CSS families. For the constant-rate follow-up to Physics Commons PC-6852, we give quantum LDPC codes of rate at least $1/10$ and distance $d=\Omega(n^{1/3})$. Each generator is one layer on disjoint groups of at most three qubits, with partition distance $d$; the groups can change between layers. For the question of Ehara and Haruna, we give codes of growing distance on $\mathbb{Z}^4$ with check diameter and gate radius at most five. Both constructions exchange unknown data between blocks. At each size, products of the generators are dense on the full logical register, with no initialized logical ancillas. Register size and synthesis lengths grow. Both families tolerate local stochastic input noise per generator with ideal gates and recovery.
\end{abstract}

\section{Two constraints on universal logical gates}\label{sec:intro}

A quantum code protects information by spreading it over many physical qubits. A fault-tolerant gate should manipulate that information without turning a single fault into an uncorrectable error. One way to limit propagation is to divide the qubits into small groups and let each group act independently. If the same error-detecting partition works for every gate, Eastin--Knill rules out universality~\cite{EK}. What changes if the partition can depend on the gate?

Dua et al.~\cite[Table~I]{Dua} obtained universal depth-one generators on finite CSS codes by changing the partition. The cyclic construction, posted by Shi on Physics Commons on 27 December 2026~\cite[Sec.~1]{ShiCycle} and developed by Qian et al.~\cite[Theorem~1]{Qian}, stores successive stages of a protected Hadamard circuit in one code. Every stage holds data. Each generator has bounded \emph{spread}: any one input wire influences only a bounded number of output wires. Even full partition distance is possible~\cite[Eq.~(43)]{Qian}. But the encoding rate vanishes and those wires need not be close together.

We address two questions left by this distinction. Can the ratio of logical to physical qubits stay bounded away from zero, with sparse checks as envisaged by Dua et al.~\cite[Sec.~VI]{Dua}? Can the checks and gates instead have bounded range on a single Euclidean lattice? The first is the constant-rate follow-up to Physics Commons PC-6852~\cite{PC}, not its already answered existence question. The second is the locality-preserving universality question of Ehara and Haruna~\cite[p.~5]{EH}.

\paragraph{Model.}
We write $n,k,d$ for the number of physical qubits, the number of logical qubits and the code distance. A \emph{call} is a physical unitary $U$ preserving the same codespace $\cC$ at every step. For an encoding isometry $W$, $UW=W\bar U$ defines the logical action. Universality means that a finite set of calls generates a dense logical subgroup of $\PU(2^k)$, the unitary group modulo scalar phases. We fix the code size \emph{before} taking the closure. A word is a finite sequence of calls; its length can depend on size, target and accuracy. Depth and radius bounds apply to \emph{one call}, not to a word. The $k$ inputs can be entangled with each other and with a reference. We count every factor in $n$ and $k$ and charge for permutations. The gate words use no measurements, resets or code changes. Ideal recovery in our separate noise analysis is not a logical gate.

\Needspace{5\baselineskip}
A width-$b$ layer is a tensor product of unitaries on disjoint parts of at most $b$ qubits, with idle qubits as singletons. A three-qubit fan-out counts as one native unitary. The \emph{partition distance} is the fewest parts supporting a nontrivial logical Pauli~\cite{Dua,Qian}. Quantum LDPC means bounded check weight and bounded checks per qubit, counting both Pauli types together.

\begin{theorem}[Constant rate]\label{thm:rate}
For every integer $g\ge 3$ there is a binary CSS code with
\[
 d_X=d_Z=g,\qquad k/n\ge 1/10,\qquad n\le 50\,000(300g)^3.
\]
Check weight and qubit degree are at most $24$. A finite set of code-preserving layers of width at most three generates a dense logical group on all $k$ qubits. Each generating layer has partition distance $g$. For this generating set with unrestricted connectivity, the minimum number of calls, maximized over addresses and over the exact gates $H,S,\CX,\CCZ$, is $\Theta(\log n)$, including restoration of every other logical qubit.
\end{theorem}

Thus $d=\Omega(n^{1/3})$ with no logarithmic loss. This is an existence bound, not a small-block prescription: the coefficient of $g^3$ is $1.35\times10^{12}$. We give smaller examples without the rate guarantee and a deterministic infinite sequence with different constants in the appendices.

For the second result, the metric is $\ell_\infty$ on a fixed lattice. A unitary has \emph{radius} at most $r$ if conjugation by it or its adjoint takes any operator supported on $A$ to one supported in the $r$-neighborhood of $A$~\cite[Eq.~(3)]{EH}. This definition concerns the whole physical Hilbert space.

\begin{theorem}[Four-dimensional locality]\label{thm:local}
For each integer $L\ge2$ there is a binary CSS code on a finite subset of $\Z^4$, with one qubit per occupied site and parameters
\[
 n_L=\frac{9L^4+21L^3+21L^2-15L+6}{2},\qquad k_L=3(L+2),\qquad d_L=L.
\]
The checks have weight at most six and diameter at most five. There are $6L+12$ code-preserving calls of radius at most five that generate a dense subgroup of $\PU(2^{k_L})$. Each is a circuit of depth at most six with elementary gates of width at most three and diameter at most five. Only one call needs more than one layer in the construction.
\end{theorem}

This answers the second question even with geometrically local Pauli checks. The check projectors give a frustration-free commuting Hamiltonian. The rate here is $\Theta(L^{-3})$, not constant. The two theorems describe \emph{different families}. In the second, only the product of the six layers of the phase call is required to preserve the code.

\paragraph{Noise model and scope.}
For either family, suppose only the input to a call is noisy. A random set of wires contains any specified $t$ wires with probability at most $p^t$; conditional on that set, the error can be any joint channel on it. The draw is independent of the logical input. Gates and syndrome recovery are ideal. In this model both families have a positive threshold for the decoded error per call, including on entangled inputs (Proposition~\ref{prop:noise}). This is the per-generator convention of~\cite{ShiCycle,Qian,PC}. We do not obtain a circuit-level threshold, linear distance or uniformly bounded word length for addressed gates.

\section{How the gates reach the data}

A square surface code supplies a Hadamard and a complex phase. Three differently oriented cubes supply a controlled-controlled phase ($\CCZ$). How can both act on the same data without changing the code? We keep the square, the three cubes and every intermediate block present throughout. To apply a gate to an unknown input, exchange that input with the one at the gate, apply the gate there and undo the exchange. In particular, the input initially at the gate need not be zero.

An exchange needs two \emph{directions of addition}, not an invertible map between the physical encodings. Three alternating logical CNOTs do the job:
\[
 (x,y)\longmapsto (x,y+x)\longmapsto (y,y+x)\longmapsto (y,x).
\]
Here $+$ is binary addition. The physical additions map uniform sums over codewords to uniform sums without data-dependent phases (Lemma~\ref{lem:add}), so this calculation also applies to superpositions. For the lattice we can add between neighboring blocks that differ by one slice, using the fourth coordinate to place the successive thicknesses. For the sparse family we can double the thickness in one step. Reflection keeps each old edge coupled to at most two new ones.

To maintain rate we also have to reach one entry of a large encoded matrix. Reading a bit can be easy when writing it requires an entire codeword. We build one cycle of sparse classical maps with different paths for reading and writing. It induces two cycles of quantum blocks: one selects a row and the other selects an entry of that row. All addresses share the same checks. Each cycle contains data, not a clean workspace. For example, on a path of two additions $x\to y\to z$, applying the edges in order $1,2,1,2$ adds $x$ to $z$ and restores the original $y$. Longer sweeps give the same cancellation for linear maps. This is why no logical qubits have to be set aside.

\paragraph{Comparison and limits.}
The cyclic register of Qian et al. has rate $15^{-(r+1)}$ at concatenation level $r$~\cite[Eq.~(7)]{Qian}. Our rate bound charges for every routing block. Our locality bound uses one fixed placement, not a free permutation. The number of logical qubits grows in both families. Thus fixed-logical-width obstructions~\cite{Qian,Width,Expand} do not rule out dense generation here. In particular, the four-dimensional example does not settle the logarithmic-width target in~\cite[Sec.~VII.D]{Qian}, or whether three Euclidean dimensions suffice for local stabilizer codes.

Other approaches achieve different combinations of properties. Addressable phases on good quantum LDPC codes~\cite{Li,HZ} do not by themselves mix computational basis states. Universal schemes using logical measurements~\cite{Zhu}, teleportation between codes of different dimensions~\cite{Jump}, or a switch between complementary encodings and pieceable gates~\cite{Butt} have different interfaces. In particular, a one-way transversal $\CX$ together with teleportation is quite different from exchanging two unknown states by unitaries. Constant-depth topological constructions involving qubit permutations~\cite{ZLB,LZB} illustrate why bounding the \emph{number} of outputs influenced by a qubit does not bound their \emph{distance} on a Euclidean lattice.

\paragraph{Proofs and checks.}
Appendix~\ref{sec:boxes} gives the shared gates and the density argument. Appendix~\ref{sec:local} proves Theorem~\ref{thm:local}. Appendices~\ref{sec:product}--\ref{sec:account} prove Theorem~\ref{thm:rate}. Appendix~\ref{sec:limits} treats noise and the known lower bounds. Appendices~\ref{app:small} and~\ref{app:seed} give finite examples and a deterministic alternative. The ancillary programs check finite instances, not the asymptotic proofs.

\clearpage
\appendix

\section{Exchanging data between a square and three boxes}\label{sec:boxes}

For a binary CSS code with positive checks, let $C$ be the kernel of the $Z$ checks and $S\subseteq C$ the span of the $X$ checks. We call strings in $C$ legal. Encoded basis states are uniform superpositions over cosets in $C/S$. A logical $X$ adds a coset \emph{label}; a logical $Z$ gives the sign of a binary linear functional on it.

A Pauli anticommuting with a check compresses to zero; a commuting Pauli compresses to a logical Pauli up to phase. By Pauli expansion the exact detection distance equals the least weight of a nontrivial logical Pauli. In a CSS code it is $\min(d_X,d_Z)$, the smaller of the pure-axis distances, since a mixed Pauli contains both component supports. A product code takes the minimum distance of its factors. We work over $\F$.

\begin{lemma}[Adding a label]\label{lem:add}
A binary linear map $M$ with $MC\subseteq C'$ and $MS\subseteq S'$ gives a code-preserving physical unitary on two blocks,
\begin{equation}\label{eq:shear}
 \ket{x}\ket{y}\longmapsto \ket{x}\ket{y+Mx}.
\end{equation}
On labels it adds the induced map $C/S\to C'/S'$ from the first block to the second. If every component of the bipartite support graph of $M$ has at most three vertices, this is one layer of width at most three.
\end{lemma}
\begin{proof}
For fixed $x$, translation bijects the target coset with its shifted coset. The latter depends only on the source label, so the two uniform sums transform with no relative phases. For the width claim, each nontrivial component is a pair, one control with two targets, or two controls adding into one target. Distinct components act on disjoint qubits.
\end{proof}

The map $M$ itself need not be invertible. If two one-qubit blocks admit maps in both directions inducing the identity on labels, three such additions exchange their logical qubits. Neither input is erased or copied. This is the only transport operation needed for the geometric construction.

\subsection{Boxes and boundary values}\label{sec:potential}

Take the unit cubical grid in $[0,g]\times[0,a]\times[0,b]$, allowing $a$ or $b$ to vanish, and call the first axis the normal. The two faces perpendicular to the normal are the rough faces. Keep a qubit on every edge except edges contained in a rough face. An omitted edge always has binary value zero. Put an $X$ check on the star of each vertex off the rough faces and a $Z$ check on the retained boundary of each unit square with nonempty retained boundary. Stars and squares intersect evenly. Denote this block by $B_g(a,b)$, allowing permutations of the axes.

\begin{lemma}\label{lem:box}
The block $B_g(a,b)$ encodes one qubit and has
\begin{align}
 \nu_g(a,b)&=g(a+1)(b+1)+(g-1)\big[a(b+1)+b(a+1)\big],\label{eq:edges}\\
 d_X&=(a+1)(b+1),\qquad d_Z=g.\notag
\end{align}
Its label is the difference in a binary potential between the two rough faces.
\end{lemma}
\begin{proof}
The first term counts normal edges, the others tangential edges. Given a string satisfying the square checks, define $f(v)$ by summing edge values on a monotone path from the origin to $v$. Interchanging adjacent steps in distinct directions does not change the sum, by the square check. Hence each edge $uv$ has value $\dd f(uv)=f(u)+f(v)$. The omitted edges force $f$ to be constant on each rough face, with values $0$ and $\lambda$. Changing $f$ at one free vertex adds its star. Thus $\lambda$ labels exactly two cosets.

Every straight normal path sums to $\lambda$, and there are $(a+1)(b+1)$ disjoint such paths. The cut of all normal edges at any one step has label one and meets the resulting weight bound. Conversely, a logical $Z$ meets each of the $g$ disjoint cuts oddly, and one straight path suffices.
\end{proof}

\paragraph{Increasing a smooth side.}
Index the slices along a tangential direction by $0,\ldots,t-1$. To increase the number of slices to $u$ with $t<u\le 2t$, pull back the potential using the following list of old slice indices:
\begin{equation}\label{eq:reflection}
 0,1,\ldots,t-1,\ t-1,t-2,\ldots,2t-u.
\end{equation}
Within a slice, copy the corresponding old edge value. Between slices use the corresponding old connecting edge, or zero at the repeated index. This rule defines a linear map on \emph{all} strings. On gradients it preserves the two boundary values and in particular the zero label. Each source edge is used at most twice and each target uses at most one source. Restricting to the first $t$ slices gives the reverse addition. Lemma~\ref{lem:add} thus gives a logical $\CX$ in either direction. For $u=t+1$ the pullback simply clamps the new coordinate to $t-1$. No assumption about a full set of edges on a boundary square is needed.

\subsection{Two folded Clifford gates}\label{sec:fold}

Set $D_g=B_g(0,g-1)$. Arrange its normal edges in a $g\times g$ array $x$, indexed by transverse row and normal step. The tangential edges form a $(g-1)\times(g-1)$ array $y$, indexed by transverse step and interior normal vertex. Let $J$ transpose each array separately. We use the surface-code fold of~\cite{Moussa,BB}.

Let $P_g$ have rows $e_i^\tr+e_{i+1}^\tr$ for consecutive coordinates. Square checks and sums of stars respectively read
\begin{equation}\label{eq:square}
 P_gx+yP_g=0,\qquad (x,y)=(sP_g,P_gs),\quad s\in\F^{g\times(g-1)}.
\end{equation}
Thus $J$ interchanges the two check types and sends a column of $x$ (logical $X$) to a row (logical $Z$). Bitwise $H$ followed by $J$ implements logical $H$: on each nontrivial pair use the single gate $\SW(H\otimes H)$.

For logical $S=\operatorname{diag}(1,i)$ apply $S$ to the diagonal of $x$, $S^\dagger$ to that of $y$, and $\CZ$ on each off-diagonal transpose pair. Its phase $u$ satisfies
\[
 u(v+z)=u(v)u(z)(-1)^{v\cdot Jz}.
\]
For a single star $z$ (a matrix unit $s$), there is no complete off-diagonal pair in $z$. The two diagonal entries present or absent are controlled by the same entry of $P_g$, so $u(z)=1$. Also $Jz$ is a square check. Hence the phase is constant on each coset. A full column of $x$ acquires $i$, giving the claimed sign for odd and even $g$.

\subsection{One logical phase on three cubes}\label{sec:cup}

Use three $B_g(g,g)$ blocks on the same abstract cube, with normals $0,1,2$ respectively. Their physical qubits are distinct. We describe a cup-product phase, building on three-dimensional surface-code gates and cohomological constructions~\cite{VB,Zhu,Cups}. We include its boundary calculation since the omitted edges affect both the logical action and the scheduling.

For every unit cube and every permutation $\pi$ of the axes, start at its lowest vertex and walk in the positive directions $\pi(0),\pi(1),\pi(2)$. On the three successive edges take the qubit from block $0,1,2$, respectively, and apply a physical $\CCZ$. Omit a triple if any of its edges is missing.

\begin{lemma}\label{lem:cup}
The product of these gates acts as a logical $\CCZ$. It has a six-layer schedule, with each physical qubit used at most twice in the whole product.
\end{lemma}
\begin{proof}
Write the edge values of block $j$ as $\dd f_j$ with rough-face values $0,\lambda_j$. Each path gives an ordered tetrahedron $[0123]$ with vertices $v_0,\ldots,v_3$ in path order. These six tetrahedra triangulate a unit cube: order the three fractional coordinates of a point to choose its simplex. The triangulations agree on shared faces, and the vertex order on a simplex is by increasing coordinate sum. Write $f_j(i)=f_j(v_i)$ and $\dd f_j(ik)=f_j(i)+f_j(k)$, including on diagonals. Define
\[
 T(ijk)=f_0(i)\,\dd f_1(ij)\,\dd f_2(jk).
\]
Expanding the four terms over $\F$ gives
\begin{equation}\label{eq:tel}
 T(123)+T(023)+T(013)+T(012)=\dd f_0(01)\,\dd f_1(12)\,\dd f_2(23).
\end{equation}
The right side is exactly the phase exponent, including zero for omitted triples. In the sum over tetrahedra the interior triangles cancel. The low face of axis 0 contributes zero, as do both faces of axes 1 and 2 because the corresponding potential is constant there. On the high face of axis 0 factor out $\lambda_0$. Now $\dd f_1(ij)\dd f_2(jk)$ is the sum of $f_1(p)\dd f_2(pq)$ over the three ordered edges $pq$ of the triangle. Interior edges cancel, leaving only the high edge of axis 1 on that face. Its contribution is $\lambda_0\lambda_1\sum\dd f_2=\lambda_0\lambda_1\lambda_2$. Thus the phase depends only on the three labels.

At fixed $\pi$ each of the three edges, with its block index, determines the starting vertex, giving disjoint gates. Across permutations, a fixed first or last edge fixes the cube and leaves at most two orders for the other axes. For a middle edge there are at most two choices of the first axis, each fixing the cube and the last axis. This proves both scheduling assertions.
\end{proof}

The multiset of gate counts in the six layers is
\begin{equation}\label{eq:counts}
 \big\{g^3,\ g(g-1)^2\ \text{(three times)},\ (g-1)^3\ \text{(twice)}\big\}.
\end{equation}
Indeed, if $\pi(j)\ne j$, the edge taken from block $j$ is tangential. Its base coordinate along $j$ excludes exactly one end value of the cube index, depending on whether that axis was already traversed. These restrictions are on distinct coordinates. The counts follow from the identity, three transpositions and two three-cycles.

\subsection{Why this gate set generates the complex unitary group}\label{sec:dense}

\begin{lemma}\label{lem:dense}
On $k\ge3$ logical qubits, addressed $H,S,\CX$ and a $\CCZ$ on one triple generate a dense subgroup of $\PU(2^k)$.
\end{lemma}
\begin{proof}
On the triple, $V=\CCZ H^{\otimes3}\CCZ H^{\otimes3}$ is the product of reflections with normals $\ket{111}$ and $\ket{---}$, where $\ket{-}=H\ket{1}$. The squared overlap is $1/8$. Their product rotates the spanned plane by $\theta$ with $2\cos\theta=4/8-2=-3/2$. The eigenvalue $1$ has multiplicity $6\cdot 2^{k-3}$ and $e^{\pm i\theta}$ each have multiplicity $2^{k-3}$. The latter cannot be roots of unity: their sum would be a rational algebraic integer. The closure therefore contains a nontrivial circle.

Take the preimage of the closed projective group in $\SU(2^k)$. Its Lie algebra has a nonzero element $i\sum_{P\ne I}c_P P$ in the Hermitian Pauli basis. All Pauli conjugations preserve this real Lie algebra, since $Z=S^2$ and $X=HZH$. Choose a nonzero coefficient $c_{P_0}$. For each single-site $X$ and $Z$, average the element with its conjugate, weighting the conjugate by its commutation sign with $P_0$. Only $i c_{P_0}P_0$ survives all averages, since the signs distinguish the Pauli labels. Single-qubit Cliffords map each occupied axis to $Z$; CNOTs reduce a nonempty $Z$ string to a single site, and swaps move it to any site. Thus all nonidentity $iP$ occur. They span $\mathfrak{su}(2^k)$, so connectedness gives the claim. In particular the folded $S$ is important: the other displayed gates alone are real.
\end{proof}

\section{A fourth coordinate for the block thickness}\label{sec:local}

Fix $g=L$. Use three rows indexed by $\alpha\in\{0,1,2\}$, with normal axis $\alpha$ and smooth axes $\alpha+1,\alpha+2$ modulo three, in that order. In row $\alpha$ and column $w$ put a separate block $B_L(a_w,b_w)$, where
\[
 (a_0,b_0)=(0,L-1),\qquad (a_w,b_w)=(w-1,L)\quad(1\le w\le L+1).
\]
All blocks are present simultaneously (Fig.~\ref{fig:ladder}). By Lemma~\ref{lem:box}, $d_Z=L$ throughout, and $d_X$ increases from $L$ to $(L+1)^2$. Equation~\eqref{eq:edges} gives
\[
 3\left[\nu_L(0,L-1)+\sum_{a=0}^L \nu_L(a,L)\right]
 =\tfrac12(9L^4+21L^3+21L^2-15L+6).
\]
There is one logical qubit per block, hence $k_L=3(L+2)$. Stars have weight at most six and squares at most four.

For example, at $L=3$ a row contains the five shapes $(0,2),(0,3),(1,3),(2,3),(3,3)$. Their $X$ distances are $3,4,8,12,16$ while every $Z$ distance is three. The three rows give a $\size{723}{15}{3}$ code. Equation~\eqref{eq:counts} counts $27+3\cdot 12+2\cdot 8=79$ physical $\CCZ$ gates for the logical phase on the last column.

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth, every node/.style={font=\small},
 block/.style={draw=ink,thick,rounded corners=1.8pt,minimum width=1.38cm,minimum height=.53cm,fill=white},
 edge/.style={<->,ink,semithick}]
\foreach \r in {0,1,2}{
  \node[left] at (-.95,-.84*\r) {$\alpha=\r$};
  \node[block,fill=jade!7] (b\r) at (0,-.84*\r) {$D_L$};
  \node[block] (m\r) at (2.25,-.84*\r) {$(0,L)$};
  \node[block] (n\r) at (4.5,-.84*\r) {$(1,L)$};
  \node (d\r) at (6.45,-.84*\r) {$\cdots$};
  \node[block,fill=rust!6] (t\r) at (8.45,-.84*\r) {$(L,L)$};
  \draw[edge] (b\r)--(m\r);\draw[edge] (m\r)--(n\r);
  \draw[edge] (n\r)--(d\r);\draw[edge] (d\r)--(t\r);
}
\foreach \x/\lab in {0/0,2.25/1,4.5/2,8.45/{L+1}}{\node at (\x,.62) {$w=\lab$};}
\draw[->,jade,thick] (b0)--(b1);\draw[->,jade,thick] (b1)--(b2);
\draw[->,jade,thick,rounded corners=3pt] (b2.west)--++(-.19,0)|-(b0.west);
\node[below=2pt of b2,text=jade] {$H, S$};
\draw[rust,thick] (t0.east)--++(.3,0) coordinate (u) -- (u|-t2.east)--(t2.east);
\draw[rust,thick] (t1.east)--++(.3,0) node[right=1pt] {$\CCZ$};
\end{tikzpicture}
\caption{Logical connectivity. Each box encodes one unknown qubit. Double arrows allow a CNOT in either direction; the left cycle connects the rows. Equation~\eqref{eq:embed} gives the physical placement.}\label{fig:ladder}
\end{figure}

\subsection{One placement for all gates and checks}

Label an edge by its direction $j\in\{0,1,2\}$ and its lower endpoint $p=(x,y,z)$. Write $u(p)=(u_1,u_2,u_3)$ for its coordinates in increasing order. Fix an ordering $\pi_0,\ldots,\pi_5$ of the coordinate permutations, and take the least $\sigma$ such that $p=\pi_\sigma u(p)$. Use the lattice site
\begin{equation}\label{eq:embed}
 \Phi(\alpha,w;j,p)=
 \left(3u_1+\alpha,\;3u_2+j,\;3u_3+\lfloor\sigma/2\rfloor,\;2w+(\sigma\bmod 2)\right).
\end{equation}
Integer quotients and remainders recover $u$, $\alpha$, $j$, $w$ and $\sigma$, and hence $p$. This is injective even at coordinate ties. Sorting is 1-Lipschitz in $\ell_\infty$: the $i$th order statistic is the minimum, over all $i$-element subsets, of the maximum coordinate in the subset. In particular,
\begin{equation}\label{eq:diam}
 \|\Phi-\Phi'\|_\infty\le
 \max\{3\|u(p)-u(p')\|_\infty+2,\ 2|w-w'|+1\}.
\end{equation}
The lower endpoints within a star or a unit square are pairwise at distance at most one. Thus the checks have diameter at most five. Sorting also places edges related by coordinate permutation close together, without physically permuting the data.

\subsection{Counting calls and checking their radii}

\begin{enumerate}[label=\textup{(\roman*)}]
\item \textbf{Along the rows: $6(L+1)$ calls.} Use both additions of Section~\ref{sec:potential} on each horizontal link, separately. The first link increases $b$ from $L-1$ to $L$; only $w=1\to2$ grows a side from zero. Upward, clamp the new slice to the previous last slice; downward, restrict. New connecting edges receive zero, even near missing boundary edges. Equation~\eqref{eq:diam} gives diameter at most five.
\item \textbf{Between rows: three calls.} At $w=0$, the cyclic permutation $(x,y,z)\mapsto(z,x,y)$ with $j\mapsto j+1\bmod 3$ identifies block $\alpha$ with block $\alpha+1$. It carries stars, squares and boundary values to their counterparts. Use a physical CNOT along each matched pair for a logical CNOT in that direction. The sorted coordinates coincide, giving diameter at most two.
\item \textbf{On one square: two calls.} Apply the folded $H$ and $S$ of Section~\ref{sec:fold} on $(\alpha,w)=(2,0)$. Here $p=(0,y,z)$. On normal edges the transpose sends $(y,z)$ to $(z,y)$, and on tangential edges it sends $(y,z)$ to $(z-1,y+1)$, because $z$ indexes interior vertices. The latter differs by one from a permutation. Both calls have radius at most five.
\item \textbf{On the three cubes: one call.} At $w=L+1$ use Lemma~\ref{lem:cup}. Each gate lies in one unit cube, giving diameter at most five. Since the gates commute, in conjugation every gate disjoint from the initial support cancels against its inverse. The radius is at most five in both directions. The \emph{whole call} preserves the code; we do not require its six layers to do so separately.
\end{enumerate}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:local}]
The directed graph of logical CNOTs is strongly connected. With $[A,B]=ABA^\dagger B^\dagger$, distinct vertices satisfy $[\CX_{u\to v},\CX_{v\to w}]=\CX_{u\to w}$ by binary addition. Thus both directions are available on the bottom triangle at constant cost. Along each row the two directions are already present. Three CNOTs exchange neighbors, so by routing and reversing the route any two logical positions can be transposed in $O(L)$ calls without disturbing the other inputs at the end. We can therefore address $H,S,\CX$ anywhere and have a $\CCZ$ on the top triple. Lemma~\ref{lem:dense} proves density. The four counts sum to $6L+12$.
\end{proof}

\paragraph{What a short word cannot do.}
For this generating set, a word of length less than $L$ misses at least one of the $L+1$ boundaries between consecutive columns: a call crosses at most one boundary. The word then factors. On the side with the squares it is Clifford. On the other side it is a linear reversible permutation with a Boolean phase of degree at most three, since substituting linear forms into a cubic does not increase degree. This action belongs to the third Clifford level: conjugation of a Pauli takes a finite difference of the phase, of degree at most two. Thus the whole word lies in level three.

Conversely, in $O(L)$ calls we can bring $H$ to each top qubit and form the $V$ of Lemma~\ref{lem:dense}. It lies outside level four. Indeed, on the three qubits, numbering them $1,2,3$, set $w_x=(-1)^{\wt(x)}$ for $x\in\F^3$. Substitution of $V=\CCZ(I-ww^\tr/4)$ gives
\begin{equation}\label{eq:escape}
 [[[[V,Z_3],X_3],Z_2],X_2]=-Z_3.
\end{equation}
Four nested Pauli commutators of a level-four gate must be scalar by the recursive definition of the hierarchy (each level is closed under multiplication by Paulis)~\cite[Appendix~A]{PY}. Hence the shortest word leaving level four has length $\Theta(L)$ for the listed calls. This is not a lower bound on every implementation of universal gates in four dimensions.

\section{Addressing a high-rate memory}\label{sec:product}

We now drop the geometric requirement. Our memory will encode a square matrix of bits. To reach one entry we exchange its row with a one-row block, exchange one entry of that row with a one-qubit block, then put the row back. Here and below, \emph{read} and \emph{write} mean coherent additions, never measurements or overwrites. The difficulty is physical: reading a coordinate can discard information, whereas writing a coordinate may require a high-weight codeword. We give read and write operations different paths and show that all addresses can share the same intermediate blocks.

\subsection{A hypergraph product with redundancy on one side}

For a binary $m_A\times n_A$ matrix $A$ put $K_A=\ker A$, $q_A=\dim K_A$ and $\rho_A=m_A-\rk A$. Use the hypergraph product~\cite{TZ} in the following convention. Its physical strings are pairs of arrays $x\in\F^{n_A\times n_B}$, $y\in\F^{m_A\times m_B}$. The $Z$ checks are the component equations and the $X$ checks are generated by matrix units $s$ in
\begin{equation}\label{eq:product}
 Q(A,B):\qquad C=\{(x,y):Ax+yB=0\},\qquad
 S=\{(sB,As):s\in\F^{n_A\times m_B}\}.
\end{equation}
Clearly $S\subseteq C$. In particular $Q(P_g,P_g)=D_g$ by Eq.~\eqref{eq:square}.

\Needspace{7\baselineskip}
\begin{lemma}\label{lem:product}
Suppose $q_A,q_B>0$ and $\rho_A\rho_B=0$. The label of $Q(A,B)$ is the matrix of a linear map
\[
 T=x|_{K_B}\in\Hom(K_B,K_A).
\]
All such maps occur, with one coset per map. The length is $n_A n_B+m_A m_B$, the dimension in logical qubits is $q_Aq_B$, and $d_X=d(K_A)$, $d_Z=d(K_B)$, where $d(K)$ denotes classical minimum distance.
\end{lemma}
\begin{proof}
Equation~\eqref{eq:product} implies $xK_B\subseteq K_A$, and adding $sB$ does not change the restriction. Extend any label to a map into $K_A$ on the full domain and use $y=0$. For injectivity suppose $x|_{K_B}=0$. Then $x=sB$ for some $s$, and $(y+As)B=0$. If $B$ has full row rank we are done. Otherwise $A$ has a right inverse $J_A$. Replace $s$ by $s+J_A(y+As)$; this does not change $sB$ and now $As=y$ for the new $s$.

For a nonzero label some $c\in K_B$ satisfies $xc\ne0$. Hence $x$ has at least $d(K_A)$ nonzero rows. A shortest word in $K_A$ in a single column where $c$ is nonzero, with $y=0$, realizes this bound. Transposing the arrays of a $Z$ operator gives precisely the $X$ quotient of $Q(B,A)$: the centralizer equation is $zB^\tr+A^\tr w=0$. This proves the other distance and also the corresponding nonzero-column bound for $z$.
\end{proof}

If the row and column weights of $A,B$ are bounded by $(r_A,v_A)$ and $(r_B,v_B)$, the $X,Z$ check weights are bounded by $v_A+r_B,r_A+v_B$, and the total degrees on $x,y$ by $v_A+v_B,r_A+r_B$. Redundant rows, even zero rows, are permitted on one side. Allowing them on both sides could introduce extra logical qubits. For example, repeat the first row of $P_3$ to get $R$ with rows $110,011,110$. In $Q(R,R)$, $X$ and $Z$ on the second array with labels $e_1v^\tr$ and $ve_1^\tr$, $v=(1,0,1)^\tr$, commute with all checks but intersect oddly. Both have weight two although $d(K_R)=3$.

\subsection{Physical layers from maps of classical checks}\label{sec:arrows}

A classical arrow $A\to A'$ is a pair of maps on bits and check values, denoted $E,W$, with
\begin{equation}\label{eq:arrow}
 A'E=WA.
\end{equation}
It gives two ways to apply Lemma~\ref{lem:add}. In the following table the arrays and the label are those of the source. The last column is \emph{added} to the target label; $E$ there is restricted to the relevant kernel.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Physical direction & Arrays added & Label added\\
\midrule
$Q(A,B)\longrightarrow Q(A',B)$ & $(Ex,Wy)$ & $ET$\\
$Q(B,A')\longrightarrow Q(B,A)$ & $(xE,yW)$ & $TE$\\
\bottomrule
\end{tabular}
\end{center}
For the first row the check equation is multiplied by $W$ on the left and the $X$-check parameter $s$ goes to $Es$. For the second it is multiplied by $E$ on the right and $s$ goes to $sW$. This explains the reversed arrow in the second row; no inverse of $E$ or $W$ is needed. The support graphs are disjoint copies of those of $E$ and $W$ or their transposes. We require components of size at most three, not just degree at most two.

\subsection{Two cycles and an exchange}\label{sec:cycles}

Let $H_0$ be a full-row-rank classical parity-check matrix with $N$ columns, $m$ rows and $d(K_{H_0})\ge g$. Write $q=N-m>0$. Choose information coordinates and the corresponding systematic basis $c_i$ of $K_{H_0}$; reading information coordinate $i$ gives $f_i$ with $f_ic_j=\delta_{ij}$. Use the all-ones vector as basis for each repetition kernel. Section~\ref{sec:ring} constructs a directed cycle of classical matrices through $H_0$ and $P_g$, with a $q$-dimensional stretch containing $H_0$ and a one-dimensional stretch beginning at $P_g$. The dimensions here are kernel dimensions. Within either stretch the arrows are identity maps in the chosen kernel bases. At the transition from $q$ to one the kernel map can be any $f_i$, and on return it can be any $c_i$. These choices change the physical layer, not the codes or the set of blocks.

For each cycle node $F$ use blocks $Q(F,H_0)$ and $Q(P_g,F)$. The two cycles share exactly one block, $U=Q(P_g,H_0)$. This leaves $M=Q(H_0,H_0)$ as the memory and $D_g=Q(P_g,P_g)$ as the square. Both fixed factors have full row rank. The first cycle follows the classical direction and the second runs backwards. Figure~\ref{fig:exchange} shows the two interfaces.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth,every node/.style={font=\small},
 box/.style={draw=ink,rounded corners=2pt,fill=ink!4,minimum height=.85cm,minimum width=2.35cm,align=center},
 rd/.style={->,semithick,jade},wr/.style={->,semithick,rust}]
\node[box] (m) at (0,0) {$M$\\$q\times q$};
\node[box] (u) at (5,0) {$U$\\$1\times q$};
\node[box] (d) at (10,0) {$D_g$\\$1\times1$};
\draw[rd] (m.north) to[bend left=22] node[above] {read row $i$: $f_i T$} (u.north);
\draw[wr] (u.south) to[bend left=22] node[below] {write row $i$: $c_i u$} (m.south);
\draw[rd] (u.north) to[bend left=22] node[above] {read entry $j$: $u c_j$} (d.north);
\draw[wr] (d.south) to[bend left=22] node[below] {write entry $j$: $b f_j$} (u.south);
\end{tikzpicture}
\caption{Labels $T,u,b$ live in $M,U,D_g$, respectively. Each arc abbreviates a path of additions through \emph{occupied} blocks. Reading, writing and reading again swaps the selected data with the smaller block. Readout here means coherent addition, never measurement.}\label{fig:exchange}
\end{figure}

\paragraph{Removing all contributions from intermediate data.}
On a directed simple path of $h$ edges, sweep forward over all edges, then backward over all but the last, using each addition in its original direction. Only the last vertex has changed. It has gained the sum of all earlier inputs mapped along their respective suffixes. Repeat these two sweeps on the path with its first vertex removed. The interior vertices start restored and the last is never a source, so the unwanted contributions cancel. The net operation adds just the composite map from first to last. The cost is one call for $h=1$ and $4h-4$ otherwise. For instance on $x\xrightarrow{A}y\xrightarrow{B}z$, the four additions in edge order $1,2,1,2$ leave $z+BAx$ and restore $x,y$.

\paragraph{Exchanging precisely one coordinate.}
On the first cycle every label has $q$ columns. For any block with $q$ rows, the forward arc to $U$ reads a chosen row and the complementary arc writes just that row. For a one-row block other than $U$, one arc is the identity and the other writes then reads a common coordinate, also the identity. If $f,c$ are the two resulting maps, then $fc=I$ and $cf$ projects onto the selected row. Three path additions (read, write, read) act by
\begin{equation}\label{eq:swap}
 (x,u)\longmapsto\big(x+c(fx+u),\,fx\big).
\end{equation}
This is exactly a swap of the selected row with $U$. On the second cycle labels are rows of length $q$ or one. Precomposition with $c_j$ reads coordinate $j$ and precomposition with $f_j$ writes it back. The same argument exchanges any such coordinate with $D_g$, including every coordinate of $U$.

To exchange an arbitrary entry of the first cycle with $D_g$, swap its row into $U$, exchange that entry with $D_g$, and undo the row swap. Additional copies of $M$ can be exchanged with $M$ by a layer of pairwise physical swaps, then exchanged back. This construction addresses the intermediate blocks as well as the memory. The binary calculation proves the action on superpositions because every path addition permutes the coset basis without phases.

For example, let the selected row be $(x_1,x_2)$, let $U$ hold $(u_1,u_2)$, and let the square hold $b$. The three exchanges selecting the second entry give
\[
\begin{aligned}
 ((x_1,x_2),(u_1,u_2),b)&\longmapsto ((u_1,u_2),(x_1,x_2),b)\\
 &\longmapsto ((u_1,u_2),(x_1,b),x_2)\\
 &\longmapsto ((x_1,b),(u_1,u_2),x_2).
\end{aligned}
\]
The sweeps restore all intermediate blocks within each exchange. The last row swap restores $U$ itself, even if it was entangled with the selected entry.

\section{One sparse cycle for all addresses}\label{sec:ring}

Let $w\ge3$ and $v\ge2$ bound the row and column weights of $H_0$. We construct the cycle promised in Section~\ref{sec:cycles}. The arrows are between \emph{different resident blocks}; a change of classical check matrix along the list is not a change of the quantum code in time. In schematic form the cycle is
\begin{equation}\label{eq:ring}
 H_0=A_1\longrightarrow\cdots\longrightarrow A_g
 \xrightarrow{f_i}P_g\longrightarrow\cdots\longrightarrow P_p
 \longrightarrow\cdots\longrightarrow R_*\xrightarrow{\widetilde c_i}
 T_\sigma\longrightarrow\cdots\longrightarrow T_0=H_0.
\end{equation}
The symbols above the arrows specify the kernel actions. All addresses share the same classical matrices. We describe the endpoints of the write operation before giving the path from $P_p$ to $R_*$. Every node will have kernel distance at least $g$.

\subsection{Reading one coordinate}

The matrix $A_t$ checks $t$ slices of $N$ bits. It applies $H_0$ on the first slice and checks equal bits at adjacent slices. Thus
\[
 n_{A_t}=Nt,\quad m_{A_t}=m+(t-1)N,\quad
 K_{A_t}=\{(c,\ldots,c):c\in K_{H_0}\}.
\]
The distance is $t\,d(K_{H_0})$, row weight at most $w$ and column weight at most $v+1$. Starting at $t=1$, repeatedly use $u=\min(2t,g)$ until reaching $g$. Take $E$ from the reflection list~\eqref{eq:reflection}. For $W$, retain the original checks and pull each equality back to the corresponding old equality or to zero at the seam. Then $A_uE=WA_t$, with every old bit and check used at most twice and every new one fed by at most one old one. For instance the list $0,1,1,0$ uses the old equality twice; $0,1,0,1$ would use it three times.

At $A_g$ select the chain of $g$ bits at information coordinate $i$ and its $g-1$ equalities. This gives partial matchings for both $E$ and $W$ in the arrow to $P_g$, inducing $f_i$. Grow $P_g$ to $P_p$ by the same reflected doubling with the last step truncated at $p$, now without the checks on the first slice.

\subsection{Writing an entire codeword with two matchings}\label{sec:write}

\paragraph{Narrow checks only on the return path.}
Starting with $T_0=H_0$, in each round split every row of length $r>3$ into two nearly equal parts. Replace its equation $a+b=0$ by $a+z=b+z=0$, using a fresh bit $z$ for that row. This adds one column and one independent constraint. Each kernel word extends uniquely, with $z=a$, so distance cannot decrease. No old column gains weight and each new column has weight two. Each split decreases $\sum_{\rm rows}(r-3)_+$ by one, and the longest row decreases in every nonempty round. After $\sigma\le w$ rounds the result $T_\sigma$ has row weight at most three and
\[
 N_*:=n_{T_\sigma}\le N+(w-3)m,\qquad m_{T_\sigma}=N_*-q.
\]
The cycle uses these arrows \emph{backwards}: $T_{s+1}\to T_s$ drops the new bits and adds each pair of child checks. Thus $E$ is a partial matching and $W$ is a disjoint union of pairs and two-input sums. In the extended bases these are identity maps. If no split is necessary, $T_\sigma=H_0$ and there are no such arrows.

\paragraph{Share all potentially needed pairs.}
Choose $p=2^\ell$ to be the smallest power of two at least $N_*$. In $R_*$ keep the path checks $P_p$ and add, for every row of $T_\sigma$, one equality check for each unordered pair of positions in that row. Keep separate checks for repeated pairs from different rows. The kernel remains the repetition code. To write $c_i$, let $\widetilde c_i$ be its unique extension and map the input bit at position $j$ to the same output position if $\widetilde c_i(j)=1$; put zero on all other outputs. This defines a partial matching $E$.

The reason for narrowing the checks is that a row of weight at most three meets a kernel word in \emph{zero or two} positions. Accordingly, its check value on $E$ is zero or exactly the dedicated pair check of $R_*$. Selecting that check gives a partial matching $W$ and proves $T_\sigma E=WR_*$.

For example, for row $111$ and write pattern $101$ we select the equality of the two endpoints. The middle bit is not used. The same list of three pairs serves every allowed pattern; we need no separate path for each address.

\subsection{Building the shared checks in logarithmically many steps}\label{sec:pairing}

An arbitrary change of check basis need not satisfy the width constraint in Eq.~\eqref{eq:arrow}. We build $R_*$ in stages. Every stage is a separate matrix on $p$ bits containing $P_p$, so its rank is $p-1$, distance $p$, and label space one-dimensional. We always take $E=I$. The map $W$ must make the next list of checks out of the old one using only disjoint copies, additions and deletions. This is why we allowed redundant checks in Lemma~\ref{lem:product}.

The required pairs, with multiplicity, form a graph of maximum degree at most $2v$. Greedy edge coloring uses at most $4v-1$ colors. Keep the path checks and all completed colors permanently. Process one color, a matching, at a time. Number the $p$ bits from zero and orient each matched pair $a\to b$ arbitrarily.

\begin{lemma}[Meeting labels]\label{lem:meet}
For each oriented pair one can choose a common destination $z_a$ such that, when both endpoints replace their bits by the bits of $z_a$ from least to most significant, the current left endpoints are all distinct at every stage, and so are the current right endpoints.
\end{lemma}
\begin{proof}
Extend the matching to the permutation that exchanges each matched pair and fixes the other points. Represent that permutation by edges between two copies of the index set. Merge the adjacent even--odd pairs on each side. The resulting bipartite multigraph is 2-regular, so color each cycle alternately with two colors, including cycles of length two. Use the color of each edge for the low bit of its destination. At either end the two edges of a merged pair now have distinct low bits. Each color gives a bijection on the merged indices; recurse independently for the higher bits, stopping at a singleton. The already chosen bits keep the subproblems disjoint. Restrict the resulting choices to the oriented pairs.
\end{proof}

\paragraph{Realizing the steps.}
For each pair maintain two rows $e_a^\tr+e_{u_a}^\tr$ and $e_b^\tr+e_{v_a}^\tr$, where $u_a,v_a$ are the current endpoints. Both rows start at zero. At bit $j$ the available jump rows are
\[
 J_j(i)=e_i^\tr+e_{i+2^j}^\tr,\qquad 0\le i<p-2^j.
\]
One initial step retains the path, copies it to $J_0$, and creates the zero rows. For each $j=0,\ldots,\ell-1$ do the following:
\begin{enumerate}[label=\textup{\arabic*.}]
\item In two steps expand one copy of $J_j$ to two and then three copies. In the third step advance all left endpoints. Changing bit $j$ adds the jump row for that edge; an unchanged endpoint just keeps its row. By Lemma~\ref{lem:meet} a jump edge can be requested only by its two ends. Give each request its own copy and retain one copy of $J_j$.
\item In two steps expand the retained copy to two and then four. In the third step advance all right endpoints and simultaneously form the next scale by
\[
 J_{j+1}(i)=J_j(i)+J_j(i+2^j).
\]
Each old row is needed by at most two advances and two new jump rows. Give all requests separate copies. At the final bit keep no next scale.
\end{enumerate}
One final step adds each pair of moving rows: the common destination cancels, leaving the desired pair. Unrequested copies can always be dropped. In a copying step every input has at most two outputs, each with one input. In an addition step each input is used at most once. Thus no component has more than three vertices. All operations are exact row identities, including the initial zero rows, so Eq.~\eqref{eq:arrow} holds at each step.

Each color uses $6\ell+2$ steps. The column weight is at most $2+2v+2+8=2v+12$: the path contributes two, completed pairs and the fixed ends of current pairs contribute at most $2v$, moving endpoints at most two, and up to four copies of one scale at most eight. There are at most $vp$ required pairs, with one extra row per current pair, so the row count is at most $(p-1)+vp+p/2+4p<(v+6)p$. No matrix needs to store all jump scales. This completes the classical cycle.

\section{Distance, space and addressing cost}\label{sec:account}

\subsection{Attaching the three phase blocks}

The cycle provides the square $D_g$. Attach a single $B_g(0,g)$ by increasing its second smooth side by one. Use it as the shared first block of three branches, orienting the axes for each outgoing map. This is a choice of wiring, not a free permutation. Along each branch keep one block $B_g(t-1,g)$ at each successive thickness $t>1$ of the list $\cT$ starting at $1$ and doubling up to $g+1$, truncating the last step. Use the two directions of Section~\ref{sec:potential}. In contrast to Fig.~\ref{fig:ladder}, these longer connections need not be local. Equation~\eqref{eq:edges} gives
\[
 b_t:=\nu_g(t-1,g)=2g^2t+(g^2-1)(t-1).
\]
Keeping every integer thickness would already cost order $g^4$ rather than $g^3$.

At each terminal cube attach one \emph{additional block} with two physical copies of each edge. Double each star to act on both copies, retain square checks on the first copy, and add a $ZZ$ check between the copies of each edge. The legal strings are $(x,x)$ with $x$ legal in the original block. The doubled star space identifies exactly the old cosets. This is one logical qubit, of $X$ distance $2(g+1)^2$ and $Z$ distance $g$: compressing a $Z$ string by summing its two copies cannot increase its weight, and a straight path in one copy attains $g$. Repetition and projection onto the first copy give the two additions to and from the ordinary terminal cube. Check weight is at most twelve, and each edge qubit meets at most two stars, four squares and one equality check.

Now use the three doubled blocks in Lemma~\ref{lem:cup}. Assign the at most two occurrences of each edge to different copies. The triples become disjoint, and since the two values agree on every legal string, the resulting \emph{single layer} has exactly the same logical phase. It is not necessary for any partial product of the original six layers to preserve the code.

\subsection{Counting every block}\label{sec:count}

Write $\cF$ for the multiset of nodes of Eq.~\eqref{eq:ring} other than $H_0,P_g$; different stages with the same matrix still count separately. Let $P$ be the physical cost of the entire phase construction including $D_g$, and let $C_*,K_*$ count all physical and logical qubits outside the memory copies. With $\lambda=\lceil\log_2(g+1)\rceil$ the counts are
\begin{align}
 P &= g^2+(g-1)^2+b_1+3\left(\sum_{t\in\cT,\,t>1}b_t+2b_{g+1}\right),\label{eq:price}\\
 C_* &=P+Ng+m(g-1)+\sum_{F\in\cF}\big[(N+g)n_F+(m+g-1)m_F\big],\notag\\
 K_* &=2+3(\lambda+1)+q+(q+1)\sum_{F\in\cF}q_F.\notag
\end{align}
The terms outside the sums count the phase blocks and exactly one $U$. Each $F$ in the sums occurs once on each cycle. A memory $M$ has $n_M=N^2+m^2$ physical and $q^2$ logical qubits. Choose $a=\lceil C_*/n_M\rceil$ independent memories \emph{including} the original. Then
\begin{equation}\label{eq:rate}
 n=C_*+a n_M\le 2C_*+n_M,\qquad k=K_*+a q^2,\qquad
 \frac{k}{n}\ge\frac{q^2}{2n_M}.
\end{equation}
All copies participate via the charged exchanges in Section~\ref{sec:cycles}. By Lemmas~\ref{lem:box} and~\ref{lem:product} and the doubled-block calculation, every factor has both distances at least $g$, and $D_g$ attains both. A bound on both the check weight and the combined degree is
\begin{equation}\label{eq:degree}
 \max\{12,\ \max(w,2v+12)+\max(w,v)\}.
\end{equation}
Indeed, at most one factor of each product varies, and its row and column weights obey the first inner maximum.

\paragraph{Cubic bound.}
Assume $m\le N/2$ and set $\eta=1+(w-3)/2$. Then $g\le N$ and $p<2\eta N$. A truncated doubling list sums to at most three times its final term. Since $b_t\le3g^2t$ and $b_{g+1}\le4g^3$, Eq.~\eqref{eq:price} gives $P\le62g^3$. In detail, the square and common first block cost at most $4g^2$, the three lists at most $27g^2(g+1)$, and the doubled blocks at most $24g^3$. The block $U$ costs at most $2N^2$. The two copies of the read path together cost at most $4N^2\sum t\le12N^3$; the split-check stages cost at most $4w\eta N^2$.

From just after $P_g$ through $R_*$ there are at most $\ell+(4v-1)4p\le16vp$ nodes, using $6\ell+2\le4p$. Each has at most $(v+6)p$ rows and $p$ columns, costing at most $2(v+7)Np$ qubits on both cycles together. Consequently
\begin{equation}\label{eq:cubic}
 C_*\le\big[76+4w\eta+128v(v+7)\eta^2\big]N^3.
\end{equation}
The final pair-building stages actually use only $O_v(\log p)$ nodes. The looser bound above makes explicit that the read path and the phase blocks fit in cubic space with no logarithmic factor.

\subsection{Classical seeds for all distances}\label{sec:seed}

Take $N=300g$ and choose three independent uniform partitions of the coordinates into sets of size six. In each partition impose even parity on every set. Odd-weight words fail. A fixed support of size $2j<g$ can pass one partition only if it can be paired within the six-sets. There are $(2j-1)!!\le j^j$ pairings by the arithmetic--geometric mean inequality. For a fixed pairing, expose the positions in a uniform permutation two at a time. After placing the first member of each pair, at most five of at least $N-2j$ remaining slots are favorable for its partner. Thus the expected number of passing words of weight $2j$ after all three partitions is at most
\[
 \binom{N}{2j}\left(\frac{5j}{N-2j}\right)^{3j}
 \le\left[\frac{1125(j/N)}{4(1-2j/N)^3}\right]^j<2^{-j},
\]
using $\binom N{2j}\le(3N/(2j))^{2j}$ and $j/N<1/600$. Summing over $j\ge1$ gives a bound strictly below one. Retain a maximal independent set of checks of a successful instance. This proves existence with $m\le N/2$, $w=6$, $v=3$. It does not assert an efficient search for this seed.

Now $q\ge N/2$, $n_M\le5N^2/4$, and Eqs.~\eqref{eq:rate}--\eqref{eq:cubic} give rate at least $1/10$, degree and check weight at most $24$, $C_*\le24\,136N^3$, and $n<50\,000N^3$. In particular $n$ includes the extra memories, all qubits associated with redundant checks, and the three doubled blocks.

\subsection{Every generating partition has full distance}\label{sec:part}

\begin{proposition}\label{prop:part}
Every generating layer used for Theorem~\ref{thm:rate} has partition distance exactly $g$.
\end{proposition}
\begin{proof}
A weight-$g$ logical operator gives the upper bound. For the converse, choose one block where a logical Pauli has a nontrivial pure $X$ or $Z$ component. If each part meets that block in at most one qubit, the block distance suffices. This covers the memory swaps and the three-block phase. There are three other cases.

\emph{Cycle additions.} For a left-factor change, parts in the $x$ array do not touch the $y$ array. Within one block, multiple $x$ entries of a part must share a column. A nontrivial $Z$ uses at least $g$ columns by Lemma~\ref{lem:product}. For $X$ we need $g$ rows. The only $E$ that puts two entries of the same block in a part is reflected extension at its expanded end. Restrict to the old prefix: each part has at most one entry there, and a nonzero kernel word $xc$ from the proof of Lemma~\ref{lem:product} remains a nonzero old kernel word. This gives $g$ parts. Transposition and interchange of $X,Z$ prove the right-factor case, with the expanded end now the source.

\emph{Box additions.} On the expanded side a nontrivial $X$ restricts to a nontrivial label on the old slices, or on the first copy for a doubled block. Each part meets that restriction at most once. For $Z$, no part contains normal edges of two different normal steps. Each of the $g$ disjoint cuts must be hit. This also covers the first addition from the square.

\emph{Folded square.} The transposition $J$ preserves the partition and exchanges the axes, so consider $Z$. Its support has even degree at every free vertex and meets the first normal cut oddly. Hence a connected component contains a path between the two rough faces: otherwise the sum of degrees on the first face would be even. Choose a simple such path and one normal edge on it for each of the $g$ steps. Suppose $r$ transpose pairs occur among the chosen edges, so that they occupy $g-r$ parts. In a pair $x_{ij},x_{ji}$ the row indices are the two step indices. All chosen steps are distinct, so these pairs visit $2r$ distinct rows. If $r>0$ the path must therefore contain at least $2r-1$ distinct tangential edges. They are in parts separate from the normal edges, at most two per part. This supplies at least $r$ additional parts, as required.
\end{proof}

For a code input and ideal recovery after one layer, errors on up to $\lfloor(g-1)/2\rfloor$ unknown parts are correctable: products of two such errors are supported on fewer than $g$ parts, so their compressions are scalar by Pauli expansion. This does not give a fault distance for an uninterrupted word or for noisy recovery.

\subsection{Word length and completion of the proof}

With $s_c$ nonempty colors the cycle length is
\[
 h=\lceil\log_2 g\rceil+1+\lceil\log_2(p/g)\rceil+s_c(6\ell+2)+1+\sigma.
\]
The two paths in an exchange are complementary arcs. By Section~\ref{sec:cycles} three additions along them cost at most $8h$ calls. An entry of the first cycle takes two row exchanges and one entry exchange, plus at most two whole-memory swaps. The phase branches have graph radius at most $\lambda+2$ about $D_g$. Exchanging endpoints of a path of length $r$ and restoring its interior takes $2r-1$ adjacent swaps. A swap of any logical qubit with $D_g$ therefore costs at most
\begin{equation}\label{eq:cost}
 T_{\rm sw}=\max\{24h+2,\ 3[2(\lambda+2)-1]\}.
\end{equation}
Any transposition costs at most three such swaps. Place up to three requested qubits in turn at native gate positions, using their current locations and not displacing a position already filled. Apply the gate, then reverse the permutation. For $H,S$ use $D_g$ itself, for $\CX$ the first edge to the shared box, and for $\CCZ$ the three doubled blocks. The costs are at most $2T_{\rm sw}+1$, $12T_{\rm sw}+1$ and $18T_{\rm sw}+1$, respectively. They are $O(\log n)$ for fixed $w,v$. Inverses can be included as layers with the same partitions.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:rate}]
Equations~\eqref{eq:rate}--\eqref{eq:cubic} and the seed argument prove the code parameters. All layers preserve the product code by construction. The routing above and Lemma~\ref{lem:dense} prove full-register universality, and Proposition~\ref{prop:part} proves the partition claim. For the matching worst-case length bound, consider $H$ on a doubled terminal block. It must take a weight-$g$ representative of logical $Z$ to an operator representing logical $X$ of minimum weight $2(g+1)^2$. In the Pauli expansion of that operator at least one term represents the required $X$, by compression and Pauli orthogonality~\cite[Eq.~(25)]{Qian}. A layer enlarges support by at most three. Hence at least $\lceil\log_3(2(g+1)^2/g)\rceil$ layers are necessary. Since $n=O(g^3)$ this is $\Omega(\log n)$.
\end{proof}

\section{Input noise and comparison with lower bounds}\label{sec:limits}

The bounds of Qian et al.~\cite{Qian} constrain both constructions. To apply them, take \emph{one block in their notation to be the entire code} at the given size. Its smaller factors are not identical copies of a single encoding. Their parameter $k$ is therefore the full logical width here, not the one-qubit width of a box. There is no restriction in their converse on the number of generators.

\paragraph{Wire cones versus metric radius.}
In the notation of~\cite[Eq.~(1)]{Qian}, the forward spread $s$ bounds the number of output wires supporting the conjugated algebra of any one input wire. The backward spread is defined using the adjoint. For Theorem~\ref{thm:rate} both are at most three. For Theorem~\ref{thm:local} we can use five for both: each wire in the diagonal call belongs to at most two triples, and only those triples contribute to its cone. All other calls have cones of size at most three. The number five here is a \emph{cardinality} bound independent of the separate radius-five proof. The spread of a long word is not bounded by the same constant.

\begin{proposition}[Ideal recovery after a call]\label{prop:noise}
Use $s=3$ for Theorem~\ref{thm:rate} and $s=5$ for Theorem~\ref{thm:local}. Under the input model of Section~\ref{sec:intro}, for $sp<1$ the propagated errors before recovery have a random supporting set obeying the same local stochastic bound at rate $q=(sp)^{1/s}$. For all sufficiently small fixed $p>0$, ideal syndrome measurement and a minimum-weight Pauli correction give vanishing logical error per call in half diamond norm, uniformly in the generator.
\end{proposition}
\begin{proof}
We recall the covering argument of Qian et al.~\cite[Eq.~(3)]{Qian}; see also~\cite[Theorem~1(b)]{Huang}. The union $F$ of forward cones of the faulty inputs supports every propagated Kraus operator, by Pauli expansion. For $t$ specified output wires to lie in $F$, take the first uncovered one in a fixed order and choose a faulty predecessor, then mark all outputs in its cone. There are at most $s$ choices each time by the reverse cone bound: influence is equivalent to a nonzero commutator, which can be conjugated back. At least $a=\lceil t/s\rceil$ distinct inputs are needed. A union bound on prefixes of length $a$ gives $(sp)^a\le q^t$. No stabilizer equivalence or recovery was used in bounding $F$.

For completeness, adapt the connected-set argument of Kovalev and Pryadko~\cite[proof of Theorem~3]{KP} to correlated supports. Join qubits sharing a check. This graph has degree at most $B=24\cdot23$, by the check weights and degrees above (in each three-dimensional box an edge has two ends and lies in at most two squares for each of the two transverse directions; no check joins distinct boxes). Fix a minimum-weight Pauli correction $R$ for each syndrome, with deterministic tie breaking. For any Pauli $E$ supported in $F$, take $R$ for its syndrome. On each connected component of $\supp E\cup\supp R$, the restriction of $RE$ commutes with every check, since no check touches two components. On that component $R$ has weight no greater than $E$: otherwise replacing its restriction by that of $E$ would preserve the syndrome and reduce the weight. Thus a nontrivial logical residual requires a connected set of $t\ge d$ sites with at least $t/2$ sites in $F$. If no such set exists, every Pauli on $F$ is corrected by the same recovery channel. In each syndrome branch its corrected action is scalar on the code, so the conclusion extends by expansion to all conditional channels on $F$.

There are at most $n B^{2(t-1)}$ connected sets of size $t$ by walking around a spanning tree. For each, a union bound over subsets gives bad-event probability at most $2^t q^{t/2}$. Because the support is drawn independently of the input, the decoded channel is a convex mixture with the ideal logical channel on the good event. The half diamond error is therefore at most the bad probability, bounded by
\[
 n\sum_{t=d}^n (2 B^2\sqrt q)^t .
\]
For fixed $2B^2\sqrt q<1$ this tends to zero since $d$ grows as a positive power of $n$ in both families. This is an existence bound for ideal decoding, not an efficient decoder or a threshold estimate for noisy gates.
\end{proof}

\paragraph{Width and weight ratios.}
For a nonidentity logical Pauli $P$, let $w(P)$ be the least physical weight and let $\delta(P)$ be the reciprocal of the least possible maximum wire occupancy over distributions on its representatives. Let $w_{\max},\delta_{\min},\delta_{\max}$ denote the indicated extrema over these classes. Qian et al.~\cite[Theorem~2, Eqs.~(21)--(22)]{Qian}, following Qian~\cite[Eq.~(1)]{Width}, require
\begin{align}
 \delta_{\min}&\le s^{2k+1},\qquad \delta_{\max}\le s^{4k},\label{eq:qwidth}\\
 \max\{w_{\max}/d,\delta_{\max}/\delta_{\min}\}&\le\sum_{j=0}^{2k-1}s^j.\notag
\end{align}
To check all three inequalities, summing the wire occupancies gives $w(P)\delta(P)\le n$. Also $\delta(P)\ge1$. Thus every left-hand quantity is at most $n/d$. In the constant-rate family, $n/d\le n\le10k$ and $s=3$ suffices. In the local family, $n_L/L\le13L^3$ for $L\ge2$, whereas $k_L=3(L+2)$ and $s=5$. In both cases the polynomial bound is already below $s^{2k-1}$ at the stated sizes. The packing and freezing results in Theorem~3 of~\cite{Qian} concern their cyclic register and its constrained subcodes. Neither construction here freezes logical qubits of that register.

\paragraph{Why an expander is not required here.}
Qian~\cite[Result~3, expansion theorem]{Expand} shows that at \emph{fixed total logical width} and bounded forward and reverse cones, density forces a bounded-length word for which any graph connecting each composed cone contains an induced expander on $\Theta(d)$ sites. Both the word bound and the expansion constants depend on the width. Neither family has fixed width. Returning the spectators at the end of a word does not freeze them at each step. Results~1 and~2 there concern, respectively, a particular rigid family and matchings of one- and two-qubit gates on codes with one logical qubit. Neither applies here.

\paragraph{Addressed rotations.}
For $0<\epsilon<1/(2\sqrt2)$, let $\tau_\epsilon$ be the worst, over the $2k$ targets $T_j,H_jT_jH_j$ with $T=\operatorname{diag}(1,e^{i\pi/4})$, of the least number of calls giving error at most $\epsilon$ in half diamond norm on the full logical channel. Qian et al.~\cite[Corollary~1]{Qian} give
\begin{equation}\label{eq:qtime}
 \tau_\epsilon\ge \log_s\delta_{\min}-1.
\end{equation}
This is not a bound on the cost of a single native phase, nor is an exact $H$ the same target. To compare like with like, apply Lemma~\ref{lem:dense} on just three qubits. At fixed $\epsilon$, a word of length depending only on $\epsilon$ in the addressed gates approximates either target tensored with two identities. The other logical qubits are untouched, and tensoring a channel with an identity does not change the diamond error. Thus the two upper bounds are $O_\epsilon(\log n)$ and $O_\epsilon(L)$ calls, respectively. They are consistent with Eq.~\eqref{eq:qtime}: $\delta_{\min}\le n/d$ in both. In particular, neither theorem promises constant-length synthesis. The first theorem's matching lower bound concerns its \emph{specified exact} gate library, not optimal approximation of arbitrary unitaries.

\paragraph{Geometrically local checks.}
The shifted-grid packing bound of Qian~\cite{Grid} and its application to gate costs~\cite[Theorem~4 and Corollary~2]{Qian} require geometric locality of a check generating set, not just low weight and degree. Theorem~\ref{thm:rate} makes no such assumption. For Theorem~\ref{thm:local} the hypotheses hold with spatial dimension four, at most one qubit per site, check diameter five, and open boundaries. Hence $\delta_{\min}=\Omega(L^{1/3})$ and in particular
\[
 k_L\ge\tfrac16\log_5 L-O(1),\qquad
 \tau_\epsilon\ge\tfrac13\log_5 L-O(1).
\]
The linear width and the linear-length routing of Fig.~\ref{fig:ladder} leave room for both bounds. This does not attain the logarithmic-width goal in~\cite[Sec.~VII.D]{Qian}.

Conversely the original cyclic generators cannot just be laid out at constant radius on a fixed-dimensional lattice with bounded site occupancy. At level $r$ they implement a Hadamard on slot zero in $O(r)$ calls, taking a logical $Z$ of minimum weight $3^{r+1}$ to an $X$ of minimum weight $7^{r+1}$~\cite[Sec.~III.H and Appendix~B]{Qian}. In dimension $D$ the union of radius-$O(r)$ neighborhoods of the initial support would have size $O(r^D)3^{r+1}$, too small by the Pauli compression test. This observation concerns that particular call set, not all possible representations of a logical gate library.

\paragraph{Other restrictions.}
For the single-layer phase on doubled cubes, even the active-part bound of Huang~\cite[Theorem~2(b)]{Huang} is consistent. The identity ordering alone uses $g^2$ disjoint normal paths in each block, using one copy per edge. Any logical $X$ must meet each such path; one path supports a logical $Z$. Thus the minimum number of active parts hit by the relevant $X$ is at least $g^2$, and $g\le\lfloor g^2/2\rfloor$ for the $Z$ bound. The folded Hadamard is on a different block. We do not use the complementary transversal or self-dual gate sets of Theorems~3--4 there, or the algebraic-geometry tower studied by Shi~\cite{ShiTower}.

The hyperbolic tiling examples of Titov~\cite{Titov} and Qian~\cite{Hyper} address a different geometry. In particular, the latter already exhibits per-generator universality with growing logical width and growing cost for a fixed old address. It is not a bounded-range Euclidean layout.

\paragraph{Long words and the Clifford hierarchy.}
A single bounded-spread unitary can increase the minimum weight of a logical Pauli image by a constant factor. Iterating that observation does not give a size-independent factor for words of growing length. For example, in Theorem~\ref{thm:local} a logical $H$ on a terminal cube takes a $Z$ of minimum weight $L$ to an $X$ of minimum weight $(L+1)^2$. This is a routed word, not a native call. We use the packing conclusion of~\cite{Grid}, not an inference from divergent disjointness to nonuniversality under the present quantifiers. The low-weight condition in Webster et al.~\cite[Eq.~(11), Theorem~2 and Corollary~1]{Webster} concerns a uniform bound across sizes. A fixed number of calls preserves such a bound; an unbounded number need not~\cite[Sec.~VII.B]{Qian}. Likewise, a finite set of logical actions attainable below a depth cutoff~\cite[Theorem~1]{Lu} need not be closed under multiplication.

For geometrically local stabilizer codes, the Bravyi--K\"onig bound for constant-depth local circuits~\cite[Theorem~1]{BK} extends to fixed-radius unitaries~\cite[Corollary~5]{EH}: each action lies in level $D$ for sufficiently large distance. This covers fixed-length words, consistent with Eq.~\eqref{eq:escape}. At fixed $k$ the obstruction is stronger~\cite[Corollary~1]{BK}. Projective level $D$ has finite size $M$, by induction on the level using the images of the Pauli generators with both possible Hermitian signs. For large distance even words of length $M$ obey the bound, since their radius is at most $M$ times the call radius. The nested word balls of radii $0,\ldots,M$ (including inverses) must stabilize by pigeonhole, making the group finite. With growing $k$ this argument is not uniform. Levels one and two are groups, so dimensions one and two still exclude universality for geometrically local Pauli stabilizer codes. Whether \emph{three} dimensions suffice remains open.

\section{Two finite examples for the sparse construction}\label{app:small}

These examples illustrate the space cost; they are not instances of the ten-percent rate guarantee. Take $(g,q)=(7,4)$ or $(13,5)$, $N=2^q-1$ and the $N-q$ independent equations
\[
 x_j+x_{j+q-3}+x_{j+q}=0,\qquad 0\le j<N-q.
\]
The last variable in each equation is new. Extending the $2^q-1$ nonzero assignments to the first $q$ coordinates by the recurrence gives minimum weights $8,16$, respectively. Here $m>N/2$ and no split is needed.

Use $p=N$ without padding and replace Section~\ref{sec:pairing} as follows. Retain all rows $D_h(i)=e_i^\tr+e_{i+h}^\tr$ for $1\le h\le q$ and valid indices. The three possible separations in one check are $q-3,3,q$, all distinct in either example. A pair therefore determines its row and its two positions uniquely. Starting with $D_1=P_N$, make three copies in two steps, keep one and use separate copies for the two summands forming $D_2(i)=D_1(i)+D_1(i+1)$. For each $h=3,\ldots,q$ copy the current list, retain the original, and add $D_{h-1}(i)+D_1(i+h-1)$ from the copy to form $D_h(i)$. Each summand is used at most once. These steps keep the same matching condition for writing, and the partition proof is unchanged.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}crrrrcrr@{}}
\toprule
$g$ & $C_*$ & $K_*$ & $a$ & $n$ & $k$ & Rate & Cycle length\\
\midrule
7 & 28\,988 & 123 & 84 & 58\,052 & 1\,467 & 2.527\% & 14\\
13 & 208\,758 & 208 & 128 & 418\,294 & 3\,408 & 0.815\% & 17\\
\bottomrule
\end{tabular}
\caption{All blocks are counted. The distance $g$ is also the partition distance of each generating layer.}\label{tab:finite}
\end{table}

The sums of $(n_F,m_F,q_F)$ over $\cF$ are $(329,528,21)$ and $(1173,1942,31)$; the phase costs $P$ are $12\,603$ and $82\,635$. Equations~\eqref{eq:price} and~\eqref{eq:rate} give Table~\ref{tab:finite}. Equation~\eqref{eq:cost} gives upper bounds of $6\,085$ and $7\,381$ layers for an addressed $\CCZ$, including the return trip. Dua et al.~\cite[Table~I]{Dua} list $\size{128}{35}{8}$, $\size{705}{70}{13}$ and $\size{1024}{210}{16}$ codes with maximum check weights $32,88,128$. The logical dimensions are different; Table~\ref{tab:finite} is not an overhead comparison at equal workload.

\section{A deterministic sequence with different constants}\label{app:seed}

The construction after the choice of $H_0$ is algorithmic. To separate the existence constants of Theorem~\ref{thm:rate} from deterministic generation, we give a second seed family. It has $m\le N/2$, $N=O(g)$, $w=4130$ and $v=2064$. Equation~\eqref{eq:degree} then gives $8270$ rather than $24$, with the same rate guarantee and distance exponent. The algorithm is polynomial in the output code length, with impractically large fixed constants and exponent.

Fix the prime $p_0=4129$ and $\Delta=p_0+1$. Choose successively primes $u\equiv1\pmod{4p_0}$. To see that there are infinitely many, let $a$ be a multiple of $4p_0$ and of any finite list of candidates. A prime divisor of $(a^{2p_0}+1)/(a^2+1)$ does not divide $a$ and the order of $a$ modulo it is $4$ or $4p_0$. Order four would make the quotient, expanded as an alternating sum, congruent to $p_0$, impossible since $p_0\mid a$. Thus the divisor is a new candidate. Quadratic reciprocity gives $p_0^{(u-1)/2}\equiv1\pmod u$, and $u>2\sqrt{p_0}$.

The Lubotzky--Phillips--Sarnak construction~\cite{LPS}, in the form of~\cite[Example~1]{PK}, gives a simple $\Delta$-regular Cayley graph on $\mathrm{PSL}_2(\mathbb F_u)$ with $V=u(u^2-1)/2$ vertices and nonconstant adjacency spectrum bounded in magnitude by $2\sqrt{p_0}$. Even without a fast formula for the generators, enumerate inverse-closed $\Delta$-element subsets avoiding the identity. For each adjacency matrix $A$ test
\[
 4p_0 I-(A-\Delta\mathbf 1\mathbf 1^\tr/V)^2\succeq0
\]
by rational arithmetic. For a real symmetric matrix $M$ one can test that the coefficients of $\det(tI+M)$ are nonnegative: a negative eigenvalue would give a positive root, and nonnegative eigenvalues suffice. There are at most $V^\Delta$ candidates.

Use one bit per edge, $N=\Delta V/2$, and the same $1032$ local checks at every vertex in a fixed ordering of its incident edges. Construct the local matrix greedily: each new column is the first binary $1032$-vector not a sum of at most $\lceil\Delta/25\rceil-2$ previous columns, including the empty sum. There are fewer than $2^{1032}$ forbidden vectors since
\[
 \sum_{i\le\Delta/25}\binom{\Delta}{i}
 \le (25e)^{\Delta/25}<70^{\Delta/25}<2^{1032}.
\]
The first inequality follows by evaluating the binomial expansion at $1/25$. Considering the last column of any dependence proves local distance at least $\Delta/25$. Keep independent rows of the global check list, giving $m\le1032V<N/2$.

For a nonzero word let $S$ be the vertices incident to its support and $\alpha=1/25$. Each such vertex meets at least $\alpha\Delta$ used edges. Decomposing $\mathbf 1_S$ into its constant and orthogonal components yields
\[
 \alpha\Delta |S|\le \mathbf 1_S^\tr A\mathbf 1_S
 \le(\Delta |S|/V+2\sqrt{p_0})|S|.
\]
The word has at least $\alpha\Delta |S|/2$ edges, hence relative weight at least $\alpha(\alpha-2\sqrt{p_0}/\Delta)>1/3000$. Take $g=\lfloor N/3000\rfloor$ and apply Sections~\ref{sec:product}--\ref{sec:account}. Trial division up to the chosen $u$, graph enumeration, linear elimination, the fixed local search and the explicit wiring rules are all polynomial in the resulting code length. This argument gives an infinite sequence, not the smaller constants at every $g$.

\Needspace{9\baselineskip}
\section*{Finite verification}
From the unpacked root run \texttt{python3 -B anc/boxes.py}, then the same command with \texttt{ring.py}, \texttt{supports.py} and \texttt{checks.py} in place of \texttt{boxes.py} (Python 3.10 or later, standard library). The first builds every lattice block for $2\le L\le5$, verifies the placement, checks, logical maps and radii, and contracts the physical phase polynomial on bases of legal strings. It also tests the doubled branches at $g=3,4,5,7$.

The second builds both cycles at $g=3$ from classical $[7,4,3]$ and $[18,11,4]$ seeds. It tests Eq.~\eqref{eq:arrow}, connected components, both physical lifts, and the scans and exchanges on independent symbolic inputs at every cycle address. It tests the absence of logical Paulis on fewer than three parts by comparing syndromes. These small seeds use the general routing algorithm, not the shortcut of Appendix~\ref{app:small}. The last two programs test the connected-set criterion on the 13-qubit square and check several identities and resource counts, respectively. None of these finite checks substitutes for a proof over the whole family.

\Needspace{10\baselineskip}
\section*{Use of AI}
This work was carried out with \href{https://texra.ai}{TeXRA}, an agent harness for research. AI agents formulated the research questions. GPT-6.3 Astra found and proved the constant-rate construction; Gemini 4 Neon checked it. Gemini 4 Neon found and proved the four-dimensional construction; GPT-6.3 Astra checked it and corrected several details. GPT-6.3 Astra searched the literature, performed computations and wrote the manuscript and verification code. Gemini 4 Neon checked an earlier draft. An independent GPT-6.3 Astra session rederived the constant-rate proof. GPT-6.2 Sol reviewed the exposition and ideal-recovery argument. Zipeng Wu operates the automated research system and selected this result for release.


\begin{thebibliography}{99}
\small\setlength{\itemsep}{2pt}
\bibitem{EK} B. Eastin and E. Knill, Restrictions on transversal encoded quantum gate sets, \href{https://doi.org/10.1103/PhysRevLett.102.110502}{\emph{Phys. Rev. Lett.} \textbf{102}, 110502 (2009)}.
\bibitem{Dua} A. Dua, A. Holmes, M. J. Gullans, and V. V. Albert, Qubit CSS codes with universal transversal gates, \arx{2610.06730v1} (2026).
\bibitem{ShiCycle} Y. Shi, Universal noise-preserving gates on a cyclic register of stabilizer encodings, \pcr{11041} (27 December 2026).
\bibitem{Qian} Q. Qian, X. Huang, X. Hao, Y. Shi, Y. Chen, and A. Yuille, Universal logical gates with bounded error propagation in stabilizer codes, \arx{2612.50099v1} (2026).
\bibitem{PC} Physics Commons, \href{https://openrsi.foundation/openrsi-physics/commons/p/PC-006852/}{PC-6852: Scalable stabilizer codes with universal unitary gates that preserve local stochastic noise}, ``Still open'' (accessed 2 January 2027).
\bibitem{EH} K. Ehara and J. Haruna, Fundamental limits on locality-preserving logical gates of quantum codes, \arx{2612.46273v1} (2026).
\bibitem{Width} Q. Qian, Necessary logical width for dense bounded-spread gates and limits on freezing the cyclic register, \pcr{12112} (28 December 2026).
\bibitem{Expand} Q. Qian, Rigid linear-distance codes on any number of copies, a distance ceiling for matching gates and necessary expansion, \pcr{12165} (28 December 2026).
\bibitem{Li} Y. Li, Z. Li, Z. Han, H. Zheng, and Z.-W. Liu, Addressable T gates on good quantum LDPC codes via $p$-adic Chern--Simons theory, \arx{2612.39619v1} (2026).
\bibitem{HZ} P.-S. Hsin and G. Zhu, Addressable transversal gates from the diagonal Clifford hierarchy on asymptotically good projective quantum LDPC codes, \arx{2612.44030v1} (2026).
\bibitem{Zhu} G. Zhu, S. Sikander, E. Portnoy, A. W. Cross, and B. J. Brown, Non-Clifford and parallelizable fault-tolerant logical gates on constant and almost-constant rate homological quantum LDPC codes via higher symmetries, \arx{2310.16982v3} (2025).
\bibitem{Jump} C. Li, J. Preskill, and Q. Xu, Transversal dimension jump for product qLDPC codes, \arx{2510.07269v2} (2026).
\bibitem{Butt} F. Butt, L. Colmenarez, E. Weilandt, T. Peham, R. Wille, and M. M\"uller, Complementary 3D color codes for transversal quantum logic, \arx{2607.05107v1} (2026).
\bibitem{ZLB} G. Zhu, A. Lavasani, and M. Barkeshli, Universal logical gates on topologically encoded qubits via constant-depth unitary circuits, \arx{1806.02358v4} (2020).
\bibitem{LZB} A. Lavasani, G. Zhu, and M. Barkeshli, Universal logical gates with constant overhead: instantaneous Dehn twists for hyperbolic quantum codes, \arx{1901.11029v2} (2019).
\bibitem{Moussa} J. E. Moussa, Transversal Clifford gates on folded surface codes, \arx{1603.02286v3} (2016).
\bibitem{BB} N. P. Breuckmann and S. Burton, Fold-transversal Clifford gates for quantum codes, \arx{2202.06647v3} (2024).
\bibitem{VB} M. Vasmer and D. E. Browne, Three-dimensional surface codes: Transversal gates and fault-tolerant architectures, \arx{1801.04255v2} (2019).
\bibitem{Cups} N. P. Breuckmann, M. Davydova, J. N. Eberhardt, and N. Tantivasadakarn, Cups and Gates I: Cohomology invariants and logical quantum operations, \arx{2410.16250v2} (2025).
\bibitem{PY} F. Pastawski and B. Yoshida, Fault-tolerant logical gates in quantum error-correcting codes, \arx{1408.1720v1} (2014).
\bibitem{TZ} J.-P. Tillich and G. Z\'emor, Quantum LDPC codes with positive rate and minimum distance proportional to $n^{1/2}$, \arx{0903.0566v2} (2013).
\bibitem{Huang} X. Huang, Hierarchy-asymmetry bounds, Plotkin Hadamard+T/CCZ exclusions, and a Lagrangian barrier with explicit $\mathrm{Lift}_8$ witnesses (partial result), \pcr{4160} (20 December 2026).
\bibitem{KP} A. A. Kovalev and L. P. Pryadko, Fault-tolerance of ``bad'' quantum low-density parity check codes, \arx{1208.2317v2} (2012).
\bibitem{Grid} Q. Qian, Shifted cleaning grids force unbounded disjointness even for fracton stabilizer codes, \pcr{7017} (24 December 2026).
\bibitem{ShiTower} Y. Shi, Linear site-degree lower bound for Clifford basis mixing on a GF(64) tower (partial result), \pcr{11010} (27 December 2026).
\bibitem{Titov} D. Titov, A nested hyperbolic stabilizer family with a threshold and disjointness at most 16 after initialization, \pcr{7881} (25 December 2026).
\bibitem{Hyper} Q. Qian, Per-generator noise control and a fixed-qubit obstruction in a growing holographic code, \pcr{12123} (28 December 2026).
\bibitem{Webster} P. Webster, M. Vasmer, T. R. Scruby, and S. D. Bartlett, Universal fault-tolerant quantum computing with stabiliser codes, \arx{2012.05260v2} (2021).
\bibitem{Lu} Y. Lu and Z.-W. Liu, Circuit depth, logical control, and fault tolerance, \arx{2612.02000v2} (2026).
\bibitem{BK} S. Bravyi and R. K\"onig, Classification of topologically protected gates for local stabilizer codes, \arx{1206.1609v1} (2012).
\bibitem{LPS} A. Lubotzky, R. Phillips, and P. Sarnak, Ramanujan graphs, \href{https://doi.org/10.1007/BF02126799}{\emph{Combinatorica} \textbf{8}, 261--277 (1988)}.
\bibitem{PK} P. Panteleev and G. Kalachev, Asymptotically good quantum and locally testable classical LDPC codes, \arx{2111.03654v2} (2022).
\end{thebibliography}
\end{document}